\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[width=165mm,height=248mm,top=23mm,headsep=7mm]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Sums of three primes from a Sidon set},
 pdfauthor={Yuchen Ding, Huixi Li, Zhixin Liu, Chaohang Ma, Zihan Zhang}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\1}{\mathbf 1}
\newcommand{\e}{\mathrm e}

\title{Sums of three primes from a Sidon set}
\author[Y. Ding]{Yuchen Ding}
\address[Y. Ding]{School of Mathematical Sciences, Yangzhou University,
Yangzhou, China, and HUN-REN Alfr\'ed R\'enyi Institute of Mathematics,
Budapest, Hungary}
\email{ycding@yzu.edu.cn}
\author[H. Li]{Huixi Li}
\address[H. Li]{School of Mathematical Sciences and LPMC, Nankai University,
Tianjin, China}
\email{lihuixi@nankai.edu.cn}
\author[Z. Liu]{Zhixin Liu}
\address[Z. Liu]{School of Mathematical Sciences, Tianjin University, Tianjin, China}
\email{zhixinliu@tju.edu.cn}
\author[C. Ma]{Chaohang Ma}
\address[C. Ma]{School of Mathematical Sciences and LPMC, Nankai University,
Tianjin, China}
\email{ma.chaohang.math@gmail.com}
\author[Z. Zhang]{Zihan Zhang}
\address[Z. Zhang]{School of Mathematical Sciences and LPMC, Nankai University,
Tianjin, China}
\email{2211056@mail.nankai.edu.cn}
\date{}

\begin{document}
\begin{abstract}
Let $53/54<\theta\le1$. We construct a Sidon set $U$ of primes
with $U(x)=x^{1-2\theta/3+o(1)}$. For every large odd integer $n$
and any nonnegative reals $a_1,a_2,a_3$ of sum $n$, we have at least
$\log n$ representations $n=p_1+p_2+p_3$ with distinct $p_i\in U$
and $|p_i-a_i|\le n^\theta$. The exponent is best possible even for
$a_i=n/3$. For $\theta=1$ and large $X$, one such $U$ above $X$ extends
every Sidon subset of $[1,X]$. The least possible threshold for $n$
is then $X^{3/2}$ up to powers of $\log X$.
\end{abstract}
\maketitle

\section{Introduction}

A set $U$ of positive integers is Sidon if all sums $u+v$ with
$u,v\in U$ and $u\le v$ are distinct. Erd\H{o}s, S\'ark\"ozy and
S\'os \cite[Problem 8]{essb}, \cite[Problem 14]{essa} asked whether
a Sidon set can be an asymptotic basis of order three. Pilatte
\cite[Theorem 5.4]{pilatte} answered this question affirmatively in
2024. Erd\H{o}s attributed the question to Nathanson and himself
\cite[p.~1419]{pilatte}.

Niu \cite[Problem 6.2]{niu} asked whether one can choose such a
basis so that each summand differs from $n/3$ by $O(n^\theta)$
for some $0<\theta<1$.
For primes, Matom\"aki, Maynard and Shao \cite[Theorem 1.1]{mms}
proved that every sufficiently large odd integer $n$ is a sum of
three primes $p_i$ with $|p_i-n/3|\le n^\theta$ for any $\theta>11/20$.
We shall require the primes to belong to a Sidon set and allow
the three centers to be prescribed.

Let $U(x)=|U\cap[1,x]|$ and let $\mathbf a=(a_1,a_2,a_3)$ be a
triple of real numbers with $0\le a_1\le a_2\le a_3$ and
$a_1+a_2+a_3=n$. Denote by
$r_U(n,\mathbf a,y)$ the number of solutions of
\[
 n=p_1+p_2+p_3,\qquad p_1<p_2<p_3,\qquad
 p_i\in U,\quad |p_i-a_i|\le y\quad (1\le i\le3).
\]
Put $r_U(n)=r_U(n,\mathbf a,n)$.

\begin{theorem}\label{thm:main}
Let $53/54<\theta\le1$. There exists a Sidon set $U$ of odd primes
such that
\[
 x^{1-2\theta/3}(\log x)^{1/3}\ll U(x)
                 \ll x^{1-2\theta/3}(\log x)^A
\]
for all sufficiently large $x$, and
\[
 r_U(n,\mathbf a,y)\ge \left(\frac{y}{n^\theta}\right)^2\log n
\]
for every sufficiently large odd integer $n$, every $\mathbf a$ as
above and every $n^\theta\le y\le n$. Here $A$ and the implied
constants depend only on $\theta$.
\end{theorem}

Taking $n=2m+3$, $a_i=n/3$ and $y=n^\theta$ in Theorem~\ref{thm:main},
we have
\[
 m=\sum_{i=1}^3\frac{p_i-1}{2},\qquad
 \left|\frac{p_i-1}{2}-\frac m3\right|
 =\frac12\left|p_i-\frac n3\right|\ll m^\theta.
\]
Since $\{(p-1)/2:p\in U\}$ is Sidon, this answers Niu's existence
question affirmatively. The infimum of such $\theta$ remains open.

Cilleruelo \cite[Theorem 1.3]{cil15} obtained a Sidon basis of order
four with one summand at most $n^\varepsilon$ for any given
$\varepsilon>0$. Answering a question of Ping Xi, Niu
\cite[Theorem 1.1]{niu} obtained a Sidon basis of order three with
one summand at most $n^{1-\eta}$ for $0<\eta<0.0527$.
For $53/54<a\le b\le1$, choose $53/54<\theta<a$ and take
$\mathbf a=(0,0,n)$ and $y=n^\theta$ in Theorem~\ref{thm:main}.
Then $p_1,p_2\le n^\theta$ and $p_3\ge n-n^\theta$.
The same substitution gives summands of sizes $O(m^a)$, $O(m^b)$
and $\asymp m$, respectively, answering a question of Csaba
S\'andor \cite[Problem 6.1]{niu} in this range.

For $\theta=1$ we can also prescribe the initial segment of the
Sidon set. Given $X\ge2$, we call a set $U$ of primes exceeding
$X$ a \emph{common tail} if $T\cup U$ is Sidon for every Sidon
set of integers $T\subseteq[1,X]$.

Put $\gamma=\sqrt2-1$. Ruzsa \cite{ruzsa} constructed an infinite
Sidon set of integers with counting function $x^{\gamma+o(1)}$.
Cilleruelo \cite{cil14} gave an explicit construction.
For a Sidon set $U$ of primes, Ye \cite{ye} asked whether
$\liminf_{x\to\infty}\log U(x)/\log x$ can be at least
$1/2-\varepsilon$ and gave an argument for $2/5-\varepsilon$.
Bailleul and Riblet \cite[Theorem 4.4]{br} showed that any infinite
Sidon set of positive integers can be replaced by one of primes
preserving this lower limit. In particular they obtained the
exponent $\gamma$. In their construction the primes lie in
$[X_j,3X_j]$ with $X_j=2^{j^3}$, leaving $(9X_j,X_{j+1})$ free of
triple sums for large $j$. Our second theorem gives the same
exponent with representations of every sufficiently large odd integer.

\begin{theorem}\label{th:onset}
Let $1/3\le\alpha\le\gamma$. For every sufficiently large $X$ there
is a common tail $U$ with $U(x)\ll_\alpha x^\alpha(\log x)^A$
for $x\ge2$ such that, for every odd integer
$n\ge X^{1/(1-\alpha)}(\log X)^B$,
\[
 r_U(n)\ge
 \begin{cases}
 n^{3\alpha-1}\log n,&1/3\le\alpha<\gamma,\\
 n^{3\gamma-1}\exp(-C\sqrt{\log n}),&\alpha=\gamma.
 \end{cases}
\]
In both cases we may require $p_1>n/9$. The constants $A,B$ depend
only on $\alpha$ and $C$ is absolute. For $\alpha=\gamma$ we may
take $A=0$.
\end{theorem}

All three summands belong to $U$. Two different representations
have no summand in common, since cancellation would give equal
pair sums. Without the Sidon condition,
Wirsing \cite{wirsing} obtained a prime basis for the large odd
integers with counting function $O((x\log x)^{1/3})$
(see also \cite[p.~317]{nathanson}). For regularly varying $F$
with $\log x\ll F(x)\ll x^2/(\log x)^3$, T\'afula
\cite[Theorem 1.3]{tafula} obtained $\asymp F(n)$ ordered
representations by three primes from a suitable set, repetitions
being allowed.

We follow Cilleruelo \cite{cil14} and Pilatte \cite{pilatte} in
using discrete logarithms of irreducible polynomials. To count
products in a residue class Pilatte \cite[Lemma 5.2]{pilatte}
used a result of Sawin \cite[Lemma 9.14]{sawin}. Here we first
count triples of primes with certain restrictions on their digits.
We then find irreducible polynomials giving these triples, using
the shifts in the note \cite{polynomial} posted by Boris Alexeev.
In the blocks common to two summands their sum determines the
unordered pair of shifts. For three summands we shall have many
choices. All logarithms are natural unless otherwise indicated.

\section{Some necessary estimates}\label{sec:common}

Suppose that, for all odd integers $n\in[x,2x]$,
\[
 r_U(n,(n/3,n/3,n/3),n^\theta)\ge f(x).
\]
Put $Y=x^\theta$ and take $[a,a+Y]\subseteq[x,2x]$ with
$a=x+20jY$, $j=0,1,\ldots$. There are $\gg x/Y$ such intervals.
If $a\le n\le a+Y$, each summand differs from $a/3$ by at most
$(2x)^\theta+Y/3\le7Y/3$. The intervals for the summands are
disjoint since $20Y/3>14Y/3$. If one contains $s$ members of $U\cap[1,2x]$, then
$s^3\ge(Y/2+O(1))f(x)$ by counting triples. Hence
\begin{equation}\label{eq:necessary}
 U(2x)\gg (x/Y)(Yf(x))^{1/3}=x^{1-2\theta/3}f(x)^{1/3}.
\end{equation}
This gives the lower bound in Theorem~\ref{thm:main} and proves
the optimality of the exponent even for $f(x)=1$. Replacing
$\theta$ by $\xi\in[\theta,1]$ in \eqref{eq:necessary}, we see that
$U(x)=x^{1-2\theta/3+o(1)}$ implies $f(x)\le x^{2(\xi-\theta)+o(1)}$
for radius $n^\xi$. Similarly, taking $\theta=1$ gives
$U(x)=x^{\alpha+o(1)}$ in Theorem~\ref{th:onset} and shows that
the exponent $3\alpha-1$ is best possible.

Let $U$ be a common tail and suppose $r_U(n)\ge1$ for every
odd $n\ge H$. Write $M=\lfloor X\rfloor$.
If $u,v\in U$ and $1\le u-v=d<M$, then
$u+1=v+(1+d)$, contrary to the Sidon property of
$U\cup\{1,1+d\}$. Thus the $i$th member of $U$ is at least $iM$.
Since all three summands exceed $X$, we have $H\gg X$. Counting
triples of sum in $[H,2H]$ gives
$H\ll U(2H)^3\ll(H/X)^3$, whence $H\gg X^{3/2}$.

More precisely, let $Y=X^{5/4}$ and suppose $r_U(n)\ge R$
for all odd $n\in[H,H+Y]$. In an ordered triple the first two
indices have sum at most $(H+Y)/M$. Once they are given, the last
summand lies in an interval of length $Y$. Counting all six orders,
we obtain
\[
 6(Y/2+O(1))R\le\frac{(H+Y)^2}{2M^2}\left(1+\frac YM\right).
\]
Since $Y/H\ll X^{-1/4}$, we have
\begin{equation}\label{eq:threshold}
 H^2\ge(6-O(X^{-1/4}))X^3R.
\end{equation}
For $R=1$ this gives $H\ge(\sqrt6-o(1))X^{3/2}$.
If $r_U(n)\ge n^{3\alpha-1}$ for all odd $n\ge H$, take
$R=H^{3\alpha-1}$ to get $H^{3-3\alpha}\ge(6-O(X^{-1/4}))X^3$.
Under the first bound of
Theorem~\ref{th:onset} we may take $R=H^{3\alpha-1}\log H$
in \eqref{eq:threshold}. Thus $H^{3-3\alpha}\ge(6-o(1))X^3\log H$.
In particular, for $\alpha=1/3$, using $\log H\ge(3/2)\log X-O(1)$,
we get
\[
 H\ge(3-o(1))X^{3/2}\sqrt{\log X}.
\]
At $\alpha=\gamma$ take
$R=H^{3\gamma-1}\exp(-C\sqrt{\log(H+Y)})=H^{3\gamma-1-o(1)}$.
It follows that $H\ge X^{1/(1-\gamma)-o(1)}$.

Even if $U$ is required to extend only pairs of odd primes up to
$X$, we still have $H\gg X^{3/2}$. In fact, take $k$ as in
Maynard \cite[Theorem 3.4]{maynardclusters} with $m=2$ and
$\varepsilon=1/100$. Suppose that $u_1<\cdots<u_k$ in $U$ lie in
an interval of length $X/5$. Put $h_i=1+u_i-u_1$. The forms
$n+h_i$ are admissible. For a prime $\ell\le k$ take
$n\equiv u_1-1\pmod\ell$, so that $n+h_i\equiv u_i\not\equiv0
\pmod\ell$. For $\ell>k$ at most $k$ classes are excluded.
With $x=y=X/4$ we have $x^{7/12+\varepsilon}\le y\le x$ and
$1\le h_i\le1+X/5\le x$. By Maynard's theorem, uniformly in these
forms, some $n\in[x,2x]$ gives two primes $p_i=n+h_i$, $p_j=n+h_j$
below $X$. But $p_i+u_j=p_j+u_i$, a contradiction.
Hence $U(2H)\ll H/X$ and the preceding count in $[H,2H]$ applies.

\section{Construction of the Sidon set}\label{sec:encoding}

We associate an odd integer $2n(P)+1$ with each of certain monic
irreducible polynomials $P$ over $\F_2$. The first $k$ blocks of
digits of $n(P)$ will determine $P$ modulo a polynomial $g_k$ of
degree $L_k$. If $\deg P=d_k$, the inequalities
\[
 2d_k<L_k<3d_k
\]
serve two purposes. A congruence between two products of two such
polynomials implies equality, whereas a given residue class contains
$2^{3d_k-L_k}$ monic polynomials of degree $3d_k$. We must also
compare integers with different numbers of blocks.

\subsection{The choice of the degrees}
For Theorem~\ref{thm:main} put $\alpha=1-2\theta/3$, and for
Theorem~\ref{th:onset} put $\theta=1$. Let $\beta=\alpha/\theta$.
Choose a sufficiently large integer $J$ and then take $X$ sufficiently
large. Write $m_0=\lceil\log_2 X\rceil+1$, $m_1=T_0-m_0$, where
\[
 T_0=\begin{cases}
 2m_0,&\theta<1,\\
 \lceil(1-\alpha)^{-1}\log_2 X+J^2\log_2\log_2 X\rceil,&\theta=1.
 \end{cases}
\]
Put $L_k=\sum_{0\le i<k}m_i$. Thus $L_0=0$ and $L_2=T_0$.
Let $\epsilon=10^{-6}(\gamma-\alpha)$. For $k\ge2$ define successively
\begin{align*}
 m_k&=\begin{cases}
 \lceil L_k/50\rceil,&\theta<1,\\
 \lceil\log_2 T_0\rceil+k-2+\lfloor\epsilon(L_k-T_0)\rfloor,&\theta=1,
 \end{cases}\\
 d_k&=\lceil\beta L_{k+1}+e_k\rceil,\qquad
 e_k=\begin{cases}
 J(k+\log_2 L_k),&\alpha<\gamma,\\
 -J\sqrt{L_k},&\alpha=\gamma.
 \end{cases}
\end{align*}
For $\alpha<\gamma$ the term $e_k$ supplies the extra polynomials
needed in Section~\ref{sec:main_proof}. At $\alpha=\gamma$ the
negative term is needed in the deletion argument below.

In the following we often write $L=L_k$. Since the $m_i$ increase
strictly for $i\ge2$, we have $k\ll\sqrt L$. For $\theta=1$ we have
$m_k\le\epsilon L+O(\sqrt L)$ and
$L_{k+1}-T_0\ge(1+\epsilon)(L_k-T_0)$, with $L_3>T_0$.
For $\theta<1$ we have $L_{k+1}\ge1.02L_k$. Hence
\begin{equation}\label{eq:steps}
 m_k\le0.021L,\qquad k\ll\sqrt L,\qquad
 k\ll_\alpha\log L\quad(\alpha<\gamma).
\end{equation}
We shall use the following inequalities.
\begin{align}
 L_k<3d_k,\qquad d_{k+12}<L_k/2,\qquad
 0<d_{k+1}-d_k<m_k,\label{eq:gap}\\
 d_{k+1}<L_k-m_0.\label{eq:mixed}
\end{align}
Indeed, $\beta\ge1/3$, and the negative $e_k$ occurs only for
$\beta=\gamma>1/3$. Also $m_k\le m_{k+1}\le1.022m_k$ for large $X$,
since for $\theta=1$ we have $m_{k+1}\le(1+\epsilon)m_k+2$.
Thus
\[
 d_{k+1}-d_k=\beta m_{k+1}+O(J(1+m_k/\sqrt L)).
\]
The error is $o(m_k)$ uniformly as $X\to\infty$. Since
$1/3\le\beta\le\gamma$, this proves the last assertion of
\eqref{eq:gap}. Moreover,
\[
 d_{k+2}-d_{k+1}\le(\gamma\cdot1.022^2+o(1))m_k
 <m_k=L_{k+1}-L_k.
\]
Thus $L_k-d_{k+1}$ increases with $k$, and it suffices to check
\eqref{eq:mixed} at $k=2$.

For $\theta<1$, $\beta\le56/159$ and $L_{k+i}\le1.021^i L_k$.
Since $(56/159)1.021^{13}<0.48$, $(56/159)1.021^4<0.39$ and
$1.021^5<1.11$, we have
\begin{equation}\label{eq:shortgap}
 d_{k+12}<0.48L_k,\quad d_{k+3}<0.39L_k,\quad
 L_{k+5}-L_k<0.11L_k.
\end{equation}
This also gives $d_3<T_0/2=L_2-m_0$.
For $\theta=1$ we claim that
\begin{equation}\label{eq:longgap}
 d_{k+12}+L_{k+12}-L_k\le\gamma L_k-\sqrt{L_k}.
\end{equation}
Indeed, $m_{k+i}\le(1+\epsilon)^i m_k+O(1)$ for $0\le i\le12$.
As $13(1+\epsilon)^{12}<14$, we get $L_{k+13}-L_k\le14m_k$. Thus the left side is at most
$\alpha L_k+21m_k+e_{k+12}+1$. For $\alpha<\gamma$ use
$21\epsilon<(\gamma-\alpha)/2$ and $e_{k+12}=O_{\alpha,J}(\log L)$.
For $\alpha=\gamma$ we have $m_k\le3\sqrt L$ by
$L\ge T_0+(k-2)(k-3)/2$, so that $J>100$ suffices.
Finally
\[
 d_3\le\alpha T_0+(J+O(1))\log_2 T_0+O(J),\qquad
 (1-\alpha)T_0-m_0\ge(1-\alpha)J^2\log_2\log_2 X-2.
\]
Since $\log_2 T_0=\log_2\log_2 X+O(1)$, choosing $J$ large gives
$d_3<T_0-m_0$, as required in \eqref{eq:mixed}.

Choose distinct monic irreducibles $\pi_i\in\F_2[t]$ of degrees
$m_i$, $i\ge0$. This is possible by the prime polynomial theorem,
since each degree occurs at most three times. Put
\[
 b_i=2^{m_i}-1,\qquad g_k=\prod_{i<k}\pi_i,\qquad
 G_k=(\F_2[t]/g_k)^\times,\qquad H_k=|G_k|=\prod_{i<k}b_i.
\]
We have $H_k\asymp2^{L_k}$ since $\sum_i2^{-m_i}$ is bounded and
$m_i\ge5$. Take $g_0=H_0=1$ and $G_0$ trivial. Fix isomorphisms
$\lambda_i:(\F_2[t]/\pi_i)^\times\to\Z/b_i\Z$. By the Chinese
remainder theorem we may write $G_k$ additively, the vector
$(\lambda_i(P))_{i<k}$ corresponding to $P\bmod g_k$.
At stage $k\ge2$ let $\cP_k$ consist of all monic irreducibles of
degree $d_k$ other than the $\pi_i$. We shall delete some members
of $\cP_k$ in Proposition~\ref{prop:pairs}.

\subsection{The digits}
Writing $[a,b]$ for an interval of integers, put
\[
 A=\{12,15\}\cup[17,21]\cup\{26\}\cup[49,51]\cup[54,57]\cup[59,60].
\]
Then
\begin{equation}\label{eq:digit_properties}
 A\cap(2A+\{0,1\})=\varnothing,\qquad [44,180]\subseteq3A.
\end{equation}
Indeed, $2A\cap[1,60]=\{24,27,52\}\cup[29,47]$ and
$[61,83]\cup[98,120]\subseteq2A$, by direct addition.
The three sets
\[
 \{15,26\}+[29,47],\quad \{12,26\}+[61,83],\quad
 \{12,26,49,60\}+[98,120]
\]
cover $[44,180]$.

For $b=2^m-1$, $m\ge5$, use digits $e+ba$ with $0\le e<b$,
$a\in A$, to the base $R=2^{m+7}$. Every digit is less than
$61b<R/2$. Thus the sum of two digits causes no carry and cannot
be a single digit, since its quotient on division by $b$ belongs
to $2A+\{0,1\}$. On the other hand, represent any residue modulo $R$
by $w+by\in[46b,46b+R-1]$, $0\le w<b$. Then
\[
 46\le y\le174+\lfloor127/b\rfloor\le178.
\]
If $e_1+e_2+e_3\equiv w\pmod b$, write this sum as $w+\kappa b$,
where $0\le\kappa\le2$. By \eqref{eq:digit_properties} we can choose
$a_1,a_2,a_3\in A$ with sum $y-\kappa$. Thus the three digits
have sum exactly $w+by$.

Our second observation concerns the shifts of the discrete
logarithms. In a field of odd characteristic the sum $u$ and the
sum of squares $v$ of two elements determine their product
$(u^2-v)/2$, and hence the unordered pair. For three elements
we use the following lemma (cf.~\cite[Section 4]{polynomial}).

\begin{lemma}\label{lem:colors}
Let $P$ be a sufficiently large integer and $E$ a field of order
$31^r$ with $P^5\le |E|<31P^5$. There is a coloring of $E$ with
$P$ colors such that for any $u,v\in E$ and any three prescribed
colors, possibly equal, the equations
\[
 t_1+t_2+t_3=u,\qquad t_1^2+t_2^2+t_3^2=v
\]
have a solution in distinct elements of the respective colors.
\end{lemma}

\begin{proof}
Put $\omega=5\in E$. Since $1+\omega+\omega^2=0$, for each
$x\in E^\times$ we obtain a solution by taking
\[
 y=\frac{v-u^2/3}{6x},\qquad
 t_i=\frac u3+\omega^{i-1}x+\omega^{1-i}y\quad(1\le i\le3).
\]
Indeed, the sum of the squares is $u^2/3+6xy=v$, and we recover
$x$ as $(t_1+\omega^2t_2+\omega t_3)/3$. Each equality $t_i=t_j$,
$i\ne j$, gives $y=cx$ for some $c\ne0$, excluding at most two
values of $x$. There are therefore at least $(|E|-7)/6$ unordered
triples of distinct elements. Any two are disjoint, since after
cancelling a common element the other two are determined.
Order each triple once and color the elements independently and
uniformly. The probability that some choice of $u,v$ and the three
colors fails is at most
\[
 |E|^2P^3(1-P^{-3})^{(|E|-7)/6}
 \le |E|^2P^3\exp\left(-\frac{|E|-7}{6P^3}\right)<1.\qedhere
\]
\end{proof}

We use one color for several consecutive blocks. Starting with
$j=1$, let $j'$ be the least index with $L_{j'}\ge L_j^2$ and
form the group $j\le i<j'$. Start the next group at $j'$.
Include block 0 in the first group. Mark blocks $j$ and $j+6$
in each group. Since $T_0\le2m_0$ for large $X$, we have $L_{i+1}\le2L_i$
for $i\ge1$. Thus $L_{j+6}\le64L_j<L_j^2$, as required. Denoting the set of starts by
$\mathcal J$, we have
\begin{equation}\label{eq:groups}
 L_j^2\le L_{j'}\le2L_j^2,\qquad j'\le2L_j^2,\qquad
 \sum_{\substack{j\in\mathcal J\\j<k}}\log L_j\ll\log L_k.
\end{equation}
The last assertion follows by summing a geometric progression
backwards.

In the group starting at $j$ the colors are
\[
 (u,v),\qquad 0\le u\le j',\quad 1\le v\le L_j^{120}.
\]
Apply Lemma~\ref{lem:colors} with this number of colors.
At each marked block $i$ let $E_i=\F_{31^{r_i}}$ be the resulting
field with its coloring. At other blocks put $r_i=0$.
A polynomial $P\in\cP_k$ uses the blocks $0,\ldots,k-1$.
For each group it meets choose a color $c$ with
$u=\min(k,j')$. At each marked block $i<k$ of this group choose
$t_i\in E_i$ of color $c$. The first coordinate of $c$ will distinguish two
summands ending in different parts of the group.

For each $i$ let $\tau_i$ be any map from the colors of its group
to $\Z/b_i\Z$. The ordinary entry of $P$ in block $i$ is
\[
 e_i(P)=[\lambda_i(P)+\tau_i(c)]_{b_i},
\]
where $[x]_b$ is the least nonnegative residue of $x$ modulo $b$.
Write the digit $e_i(P)+b_i a$ as above. At a marked block append
the $2r_i$ coordinates of $t_i,t_i^2$ in a fixed basis over $\F_{31}$,
writing each as a digit with $b=31$. Use a separate $a\in A$ for
each digit. Digits are written in order of increasing place value.

Let $C_i(P)$ be the integer so written in block $i$. Its base and
the place value of the block are
\[
 R_i=2^{m_i+7+24r_i},\qquad B_i=\prod_{l<i}R_l.
\]
In fact each coordinate uses $5+7=12$ bits.
By \eqref{eq:groups}, $r_i\ll\log L_j$ in the group starting at
$j$, so $\sum_{i<k}r_i\ll\log L_k$. The number $D_k$ of choices
of colors, field elements and auxiliary digits for $P\in\cP_k$
is independent of $P$ and of the maps $\tau_i$. Each first marked
block determines its color. Consequently,
\begin{equation}\label{eq:cost}
 \log_2 B_k=L_k+O(k+\log L_k),\qquad
 D_k\le 17^{k+2\sum_{i<k}r_i}31^{\sum_{i<k}r_i}
       =2^{O(k+\log L_k)}.
\end{equation}
The constants here are independent of $J$.

Put $Z_k=B_k^{1/\theta}$ and $S_k=\lfloor256 Z_{k+1}/B_k\rfloor$.
Choose an integer $1\le s(P)\le S_k$ and let
\[
 n(P)=\sum_{i<k} B_i C_i(P)+B_ks(P),\qquad q(P)=2n(P)+1.
\]
We have
\begin{equation}\label{eq:size}
 2\sum_{i<l} B_iC_i(P)<B_l\quad(0\le l\le k),\qquad
 B_k\le n(P)<257 Z_{k+1}< B_{k+2}/2 .
\end{equation}
The first inequality follows by doubling each digit without a carry.
For the last we need $R_{k+1}>514B_{k+1}^{1/\theta-1}$.
This holds for $\theta=1$. For $\theta<1$ use
$1/\theta-1<1/53$, $m_{k+1}\ge L_{k+1}/50$ and
$\log_2 B_{k+1}=(1+o(1))L_{k+1}$.

\subsection{The Sidon property}

\begin{proposition}\label{prop:pairs}
At each stage $k$ one can delete $O(L_k2^{d_k-\sqrt{L_k}})$ members
of $\cP_k$ so that for any maps $\tau_i$ and any one choice of
the digits for each remaining $P$, the integers $q(P)$ are distinct
and exceed $2X$. Their union with any Sidon subset of $[1,X]$ is
a Sidon set.
\end{proposition}

\begin{proof}
We first compare two sums $n(P_1)+n(P_2)$ and $n(P_3)+n(P_4)$
which are equal. There is no carry in the common blocks. At the first marked block
of its group, reduction of the coordinates modulo 31 gives the
sum and the sum of squares of the two field elements. Hence the
unordered pair of colors is the same on both sides. The shifts
cancel upon reduction of the ordinary digits modulo $b_i$.
This gives a congruence between the two products modulo $\pi_i$.
For a single integer the first marked block likewise determines
the color.

If $n(P)=n(Q)$, their stages differ by at most one by
\eqref{eq:size}. For the smaller stage $k$ we have $g_k\mid P-Q$
by the preceding observation. Since $d_{k+1}<L_k$, we get $P=Q$.

Suppose now that
\begin{equation}\label{eq:pairs}
 n(P_1)+n(P_2)=n(P_3)+n(P_4),
\end{equation}
where the stages are $a\ge b$ and $c\ge e$, respectively. We claim
that $|a-c|\le1$ and $|b-e|\le3$. If $a\ge c+2$, the left side
is at least $B_a$, whereas the right side is less than $B_{c+2}$
by \eqref{eq:size}. Interchanging the two sides gives $|a-c|\le1$.
If $b\ge e+4$, then $c\ge e+3$. In block $e+2$ the left side has
two digits at its first position and the right side has only one.
Indeed, $n(P_4)$ and the part of $n(P_3)$ below this block are
both less than $B_{e+2}/2$. Thus no carry enters the block, contrary
to \eqref{eq:digit_properties}. The other case follows by symmetry.

Write $l=\min(b,e)$, $v=\max(b,e)$ and $w=\min(a,c)$.
By the first $l$ blocks,
\begin{equation}\label{eq:firstproduct}
 g_l\mid P_1P_2-P_3P_4.
\end{equation}
Equal products give the same unordered pair by unique factorization.
Otherwise $L_l\le d_{w+1}+d_{l+3}$. If $w\le l+10$, the sum of
these degrees is at most $2d_{l+12}<L_l$ by \eqref{eq:gap}.
Consequently $w\ge l+11$.

We next show that
\begin{equation}\label{eq:secondproduct}
 (g_w/g_{v+2})\mid P_1-P_3.
\end{equation}
By \eqref{eq:size} each shorter summand and the part of each
longer summand below block $v+2$ are less than $B_{v+2}/2$.
Dividing \eqref{eq:pairs} by $B_{v+2}$ and taking integral parts,
we see that the digits of the longer summands agree in blocks
$v+2,\ldots,w-1$. Consider a group meeting these blocks.

If $j\ge v+2$, the first marked block gives equality of the two
colors. If $l\le j<v+2$, use the second marked block, since
\[
 v+2\le l+5<j+6\le l+10<w.
\]
If $j<l$, all four summands reach the first marked block, giving
equal unordered pairs of colors. Since $j'>v+2$, the first
coordinate of each longer summand is at least $\min(w,j')>v$,
whereas that of either shorter summand is at most $v$.
Thus the colors of the longer summands agree in every case.
Subtracting the shifts now gives \eqref{eq:secondproduct}.

By cancellation and injectivity we may assume that $P_1\ne P_3$
and $P_2\ne P_4$. Interchanging the two sides if necessary, take
$a=w$. For these stages we delete every $P_1$ for which
\[
 P_1P_2-P_3P_4=g_l A',\qquad P_1-P_3=(g_w/g_{v+2})B',
 \qquad A'B'(P_2-P_4)\ne0
\]
is possible. This deletion depends only on the two congruences
\eqref{eq:firstproduct} and \eqref{eq:secondproduct}. To estimate
the loss, put $D=d_{w+1}$ and $d=d_{l+3}$. Then
\[
 \deg A'\le D+d-L_l,\qquad \deg B'\le D-L_w+L_{v+2}.
\]
For given $A',B',P_4$ we have
\[
 P_1(P_2-P_4)=g_l A'-(g_w/g_{v+2})B'P_4\ne0.
\]
The right side has degree at most $D+d$, and thus has at most
$(D+d)/d_w=O(1)$ irreducible divisors of degree $d_w$.
Counting the choices of $A',B'$ and $P_4$, as in
\cite[Sections 2.4 and 4]{cil14}, we delete at most
\[
 O(2^{D+d-L_l}\,2^{D-L_w+L_{v+2}}\,2^d)
 =O(2^{d_w+\Delta}),\qquad
 \Delta=2D-d_w-L_w+2d+L_{v+2}-L_l.
\]

For $\theta=1$, \eqref{eq:longgap} gives
$L_l\le D+d\le\gamma(L_w+L_l)$. Also
\begin{align*}
 2D-d_w&\le D+m_w\le \gamma L_w-\sqrt{L_w},\\
 2d+L_{v+2}-L_l&\le2(d_{l+12}+L_{l+12}-L_l)\le2\gamma L_l.
\end{align*}
As $L_l\le\gamma L_w/(1-\gamma)$ and $\gamma^2+2\gamma=1$, we get
\[
 \Delta\le\left(\gamma-1+\frac{2\gamma^2}{1-\gamma}\right)L_w
                  -\sqrt{L_w}=-\sqrt{L_w}.
\]
For $\theta<1$, \eqref{eq:shortgap} gives
$L_l\le0.39(L_w+L_l)$, $2D-d_w\le D+m_w\le0.411L_w$ and
$2d+L_{v+2}-L_l\le0.89L_l$. Hence
\[
 \Delta\le(-0.589+0.89\cdot0.39/0.61)L_w<-0.019L_w.
\]
For fixed $w$, there are $O(w)$ choices of $l$ and only boundedly
many choices of the other stages for each $l$. By \eqref{eq:steps}
this proves the asserted bound. We have proved that the integers
$n(P)$, and hence the integers $q(P)$, form a Sidon set.

Finally let $T\subseteq[1,X]$ be Sidon. As $n(P)\ge B_2>B_1>X$,
sums of two elements of $T$ are smaller than any $q(P)$.
If $q(P)+t=q(Q)+q(Q')$ with $t\in T$, then $t$ is odd and
\[
 n(P)+(t-1)/2=n(Q)+n(Q').
\]
Since $(t-1)/2<B_1/2$, there is no carry into block 1. Its first
digit cannot equal a sum of two digits. If $q(P)+t=q(Q)+t'$,
then $t,t'$ have the same parity and
\[
 n(P)+\lfloor t/2\rfloor=n(Q)+\lfloor t'/2\rfloor.
\]
At stage $a$ such a sum lies in $[B_a,B_{a+2})$ by \eqref{eq:size}.
Thus the stages differ by at most one. For the smaller stage $k$
the blocks $1,\ldots,k-1$ agree, since neither addition carries
into block 1. These blocks include all the first marked blocks
needed to recover the colors. Hence $g_k/g_1\mid P-Q$. Its degree
$L_k-m_0$ exceeds $d_{k+1}$ by \eqref{eq:mixed}, so $P=Q$ and
$t=t'$. This completes the proof.
\end{proof}

\section{Representations with prescribed digits}\label{sec:templates}

We first construct representations without requiring the ordinary
entries to come from polynomials. Let $N=2m+3$ be odd. Fix
$\mathbf a$ as in Theorem~\ref{thm:main} with $n=N$, and take
$k\ge2$ and $y$ satisfying
\begin{equation}\label{eq:range}
 256Z_k\le m<256Z_{k+1},\qquad N^\theta\le y\le N.
\end{equation}
Write $B=B_k$, $H=H_k$ and $L=L_k$. Starting at the units place
of $m$, choose at each position below $B$ the representative
$w+by'\in[46b,46b+R-1]$ described in Section~\ref{sec:encoding},
subtract it and divide by $R$. Denote the final quotient by $z$.
Since every representative lies between 0 and $2(R-1)$,
\[
 m=D'+Bz,\qquad 0\le D'\le2(B-1).
\]
In particular $0<N-2Bz<4B+3$.

Put $W=y/B\ge512^\theta>400$. To allow $a_1=0$ we move the three
centers towards $N/3$. Let
\begin{equation}\label{eq:tops}
 \xi=\frac{y}{2N},\quad
 \zeta_i=z\left((1-\xi)\frac{a_i}{N}+\frac{\xi}{3}\right),\quad
 I_i=\{s\in\Z:|s-\zeta_i|\le W/40\}.
\end{equation}
Let $\cS$ be the set of triples $s_i\in I_i$ with sum $z$.
Since $\sum_i\zeta_i=z$, any choices of $s_1,s_2$ within $W/120$
of their centers give $s_3\in I_3$. Thus $|\cS|\asymp W^2$.
Moreover, $N\ge512B+3$ implies
$\zeta_i\ge zy/(6N)>3W/40$. It follows that
$W/20<s<z$ for $s\in I_i$, and hence $I_i\subseteq[1,S_k]$.

For $s\in I_i$, $x=Bs+u$, $0\le u<B/2$, we have $2x+1>y/10$.
Putting $a_i'=(1-\xi)a_i+\xi N/3$ we obtain
\begin{align*}
 |2x+1-a_i|
 &\le 2B|s-\zeta_i|+(2u+1)
       +(N-2Bz)a_i'/N+|a_i'-a_i|\\
 &\le y/20+5B+4+y/3<y.
\end{align*}
If $a_i=N/3$, then $\zeta_i=z/3$ and
$2x+1\ge 2Bz/3-y/20>N/9$.

Prescribe a color for each of the three summands in each group
used at stage $k$. At a marked block $i$ let $u_i,v_i\in E_i$
have as coordinates the prescribed residues $w$ modulo 31 in the
two sets of coordinate positions. By Lemma~\ref{lem:colors} choose
distinct elements of the prescribed colors with
\[
 t_{i,1}+t_{i,2}+t_{i,3}=u_i,\qquad
 t_{i,1}^2+t_{i,2}^2+t_{i,3}^2=v_i.
\]
At each of these positions the three coordinates sum to
$w+31\kappa$ for some $\kappa\in\{0,1,2\}$. Fix three auxiliary
digits in $A$ with sum $y'-\kappa$ by \eqref{eq:digit_properties}.

At the first position of block $i$ write the prescribed integer as
$w_i+b_i y_i$. For each of the three possible carries $\kappa$ fix
one ordered triple in $A$ of sum $y_i-\kappa$. Choose $e_{1,i}$
and $e_{2,i}$ freely in $[0,b_i-1]$ and put
\[
 e_{3,i}=[w_i-e_{1,i}-e_{2,i}]_{b_i},\qquad
 \kappa_i=(e_{1,i}+e_{2,i}+e_{3,i}-w_i)/b_i.
\]
Use the auxiliary triple belonging to $\kappa_i$.
With any $(s_1,s_2,s_3)\in\cS$ as the leading digits, we have
constructed $x_1+x_2+x_3=m$. Denote by $\Omega$ the set of
all ordered triples $(X_1,X_2,X_3)$ so obtained, where $X_i=2x_i+1$.
Thus
\begin{equation}\label{eq:analytic_family}
 X_1+X_2+X_3=N,\quad y/10<X_i\le N,\quad |X_i-a_i|\le y,
 \quad |\Omega|=H^2|\cS|\asymp(HW)^2.
\end{equation}
Indeed, for each triple in $\cS$ the first two vectors of ordinary
entries can be chosen in $H^2$ ways and recovered by reduction
modulo the $b_i$.

We need the following estimate uniformly in the choice of the
colors, the field elements, the auxiliary triples, $N,\mathbf a,y$
and the initial value $T_0$. Here and below $\theta,\alpha$ and
$J$ are fixed.

\begin{lemma}\label{lem:prime_count}
For every fixed $F>0$, as $L\to\infty$ we have
\[
 \frac1{|\Omega|}\sum_{\substack{(p_1,p_2,p_3)\in\Omega\\
                         p_1,p_2,p_3\ {\rm distinct\ primes}}}
       \log p_1\log p_2\log p_3
 =8\prod_{p>2}\left(1-\frac{p\1_{p\mid N}-1}{(p-1)^3}\right)
   +O_F((\log N)^{-F}).
\]
In particular, $\Omega$ contains $\gg H^2|\cS|/L^3$ ordered
triples of distinct primes.
\end{lemma}

We shall prove Lemma~\ref{lem:prime_count} in
Sections~\ref{sec:prime_estimate}--\ref{sec:average}.
For this purpose we first fix the carries.

\begin{lemma}\label{lem:templates}
For fixed $\kappa_i$, $0\le i<k$, the corresponding part of
$\Omega$ consists of all solutions of $X_1+X_2+X_3=N$ with
$X_j\in\cA_j$, where $\cA_j$ is obtained by varying the ordinary
entries and $s_j\in I_j$ independently, keeping the auxiliary digits and
the field coordinates fixed, and restricting $X_j$ to $(y/10,N]$. In particular
$|\cA_j|\le H|I_j|$.
\end{lemma}

\begin{proof}
Only the converse needs proof. In $x_1+x_2+x_3-m$ the discrepancy
at the first position of block $i$ is
\[
 e_{1,i}+e_{2,i}+e_{3,i}-w_i-b_i\kappa_i.
\]
Its absolute value is less than $3b_i$, hence less than the base
of this position. At every other position below $B$ the discrepancy
is zero. Reducing the equation successively modulo each base and
dividing by it, we see that all discrepancies vanish, and finally
$s_1+s_2+s_3=z$. Thus the carries are precisely the prescribed
ones. In particular these at most $3^k$ parts are disjoint.
\end{proof}

\section{Estimates for the binary digits}\label{sec:prime_estimate}

Give $\Omega$ the uniform probability measure. Let $M=2^K$ be the
least power of 2 exceeding $N$, and put $Q=M^{1/9}$. By
\eqref{eq:steps}, \eqref{eq:cost} and \eqref{eq:range},
\[
 L\le K\le L_{k+1}/\theta+O(k+\log L)\le1.05L.
\]
Indeed, $1.021\cdot54/53<1.05$. Since $N<M\le2N$, we have
\begin{equation}\label{eq:analytic_size}
 HW=y\,2^{-O(k+\log L)}\ge M^{\theta-o(1)},\qquad
 X_i>y/10\ge M^{0.98}
\end{equation}
for large $M$. Write $\e(t)=\exp(2\pi it)$ and let $\|t\|$ denote
the distance from $t$ to the nearest integer.

\subsection{Fixing the sum of two terms}
The following argument applies to any ordered pair of the three
summands, say $X_1,X_2$. We use the idea of Leng and Sawhney
\cite[Section 6]{ls} of fixing $X_1+X_2$ and averaging over $X_1$.

First fix $(s_1,s_2,s_3)$. In each block any two of $e_{1,i}$,
$e_{2,i}$ and $e_{3,i}$ are independent and uniform modulo $b_i$,
since the third is determined by their sum modulo $b_i$.
The blocks are independent. Next fix $\Sigma_i=e_{1,i}+e_{2,i}$
in every block. This determines $e_{3,i}$, $\kappa_i$ and the
auxiliary digits. Hence $X_3$ and $T=X_1+X_2=N-X_3$ are fixed.
For $0\le s\le2b_i-2$ there are
\[
 \ell_i(s)=\min(s+1,2b_i-1-s,b_i)
\]
choices of $e_{1,i}$ when $\Sigma_i=s$, all equally likely.
Thus $\Prob(\Sigma_i=s)=\ell_i(s)/b_i^2$, and the digit
$e_{1,i}+b_i a$ is uniform on an interval of $\ell_i(s)$ integers.

Partition this interval into maximal intervals of the form
$[u2^r,(u+1)2^r)$, $u,r$ nonnegative integers. Fix the interval
$J_i$ containing the digit. There are at most two maximal intervals
of each length, since the parent of each meets an endpoint of the
original interval. Hence
\[
 \Prob(|J_i|\le t\mid\Sigma_i=s)\le 4t/\ell_i(s),\qquad
 \Prob(|J_i|\le t)\le (2b_i-1)4t/b_i^2\le 8t/b_i.
\]
Consequently the independent variables
$\Delta_i=m_i-\log_2|J_i|\ge0$ satisfy
\begin{equation}\label{eq:dyadic_deficit}
 \Prob(\Delta_i\ge h)\le16\cdot2^{-h},\qquad
 \E\exp(\upsilon\Delta_i)\ll1\quad(0<\upsilon<\log 2\ \text{fixed}).
\end{equation}

The $\log_2|J_i|$ least significant bits of this digit are now
independent and uniform, since the left endpoint is a multiple
of $|J_i|$. Passing from $x_1$ to $X_1=2x_1+1$ shifts
them one place and fixes the units digit. Put $K_0=\lfloor3K/4\rfloor$
and fix also the binary digits of $X_1$ at positions $K_0$ and
above, numbering from 0. Denote the information so obtained by
$\cB$. Conditionally on $\cB$, we have $X_2=T-X_1$ and
\[
 X_1=c+\sum_{j\in\mathcal I}\varepsilon_j2^j,
 \qquad \mathcal I\subseteq\{0,\ldots,K_0-1\},
\]
where $c$ is fixed and the $\varepsilon_j$ are independent,
each taking 0 and 1 with equal probability. We call the positions
in $\mathcal I$ free. Since $K_0<L$, no leading digit occurs in
these positions.

Let $b(t)$ count the fixed positions below $t$, $1\le t\le K_0$.
For any fixed $D>0$, except for a set of probability $O_D(K^{-D})$,
\begin{equation}\label{eq:conditioning_failure}
 b(K_0)\le K/(\log K)^2,\qquad
 b(t)\le t/100+C_D\log K\quad(1\le t\le K_0).
\end{equation}
We also have, for some $c_0>0$,
\begin{equation}\label{eq:many}
 \Prob(b(K_0)>K_0/100)\ll M^{-c_0}.
\end{equation}
To prove both estimates, observe that any $t$ consecutive binary
positions meet $O(\sqrt t+1)$ blocks. After omitting the two end blocks
and blocks 0 and 1, the remaining $m_i$ are distinct positive
integers with sum at most $t$. By \eqref{eq:cost} the units digit,
the seven extra bits in each ordinary digit and all the field
coordinates cost $O(\sqrt t+\log K)$ positions below $t$.
The remaining loss is at most the sum of the $\Delta_i$ over
the blocks met. By \eqref{eq:dyadic_deficit} and Markov's inequality,
\[
 \Prob\left(\sum_i\Delta_i>u\right)
 \le\exp(-\upsilon u+O(\sqrt t+1))
\]
for this sum. At $t=K_0$ take $u=K_0/200$ and
$u=K/(2(\log K)^2)$, respectively. For the other assertion take
$u=t/200+C\log K$. Since $\sqrt t\le\eta t+O_\eta(1)$ for any
$\eta>0$, summing over $t$ gives \eqref{eq:conditioning_failure}
on choosing $C$ sufficiently large.

\subsection{Rational frequencies}
Write $\E_{\cB}$ for conditional expectation and put
$P(\xi)=|\E_{\cB}\e(\xi X_1)|$. We first give an estimate valid
for every $\cB$.

\begin{lemma}\label{lem:grid}
Suppose that $b$ of the $t$ positions $i,\ldots,i+t-1$ below
$K_0$ are fixed. If the points $2^i\xi$, $\xi\in\mathcal R$, are
mutually at distance at least $2^{-t}$ modulo one, then
\begin{equation}\label{eq:grid}
 \sum_{\xi\in\mathcal R}P(\xi)\ll 2^{b+t/200}.
\end{equation}
\end{lemma}

\begin{proof}
By independence,
\[
 P(\xi)=\prod_{l\in\mathcal I}\left|\frac{1+\e(2^l\xi)}2\right|.
\]
Put $\eta=\{2^i\xi\}$ and omit the factors outside the $t$ positions.
A string of $r$ consecutive free positions starting at $i+j$
contributes
\[
 2^{-r}\left|\sum_{a=0}^{2^r-1}\e(a2^j\eta)\right|
 \le\min\left(1,\frac1{2^{r+1}\|2^j\eta\|}\right)
 \ll\frac1{1+\min(v,2^r-1-v)},
\]
where $v=\lfloor2^r\{2^j\eta\}\rfloor$. The last bound follows
by locating $\{2^j\eta\}$ in $[v2^{-r},(v+1)2^{-r})$.
Summing it over $v$ gives $O(r+1)$.

Each string of the first $t$ binary digits of $\eta$ occurs at
most once, taking terminating expansions at dyadic rationals.
We may therefore sum separately over the maximal strings of
free positions and over the $b$ other digits. Each block contains
at most one string of free positions. By the preceding block count
the sum is at most
\[
 2^b\{C(t+1)\}^{O(\sqrt t+1)}\ll 2^{b+t/200},
\]
as $\sqrt t\log(t+1)=o(t)$.
\end{proof}

Assume \eqref{eq:conditioning_failure}. For integers $1\le R\le Q^2$
and real $1\le Y\le2Q^2$ we have
\begin{equation}\label{eq:sieve}
 \sum_{d\mid R}\ \sum_{\substack{n\le Y\\(n,R)=1}}
 \ \sum_{\substack{a\bmod dn\\(a,dn)=1}}P(a/(dn))
 \ll_D K^{O_D(1)}(RY)^{1/25}.
\end{equation}
Indeed, $dn$ determines $d$ and $n$ uniquely, and
$[dn,d'n']\mid Rnn'$, where brackets denote the least common
multiple. Thus distinct fractions are separated by at least
$1/(RY^2)$. Take $i=0$ and
$t=\max(1,\lceil\log_2(RY^2)\rceil)\le2K/3+3\le K_0$
in \eqref{eq:grid}. This gives
$K^{O_D(1)}2^{3t/200}\ll_D K^{O_D(1)}(RY)^{1/25}$,
including the zero frequency.

For each fixed $B_0>0$, if $1<d\le K^{B_0}$ is odd and $(a,d)=1$,
then
\begin{equation}\label{eq:smallfreq}
 P(a/d)\le\exp(-c_{B_0}K/\log K).
\end{equation}
In every $\lceil\log_2 d\rceil+1$ consecutive positions there
is a $j$ with $\|2^ja/d\|\ge1/4$. Otherwise the distances, starting
at least at $1/d$, would double at each step. By
\eqref{eq:conditioning_failure} at least $\gg_{B_0}K/\log K$
such positions are free. Each contributes
$|(1+\e(2^ja/d))/2|\le1/\sqrt2$, proving \eqref{eq:smallfreq}.

\subsection{Divisor estimates}
Let $\tau(n)$ be the number of positive divisors of $n$.
For any one of the three variables, say $Z=X_1$, and any fixed
$A\ge1$, we claim that
\begin{equation}\label{eq:divisor_moments}
 \E\tau(Z)^A\ll_A K^{C_A}.
\end{equation}
Put $\varepsilon=1/1000$. We first have, for some integer $D_A$,
\begin{equation}\label{eq:small_divisors}
 \tau(Z)^A\ll_A
 \sum_{\substack{d\mid Z\\d\le M^\varepsilon}}\tau(d)^{D_A}.
\end{equation}
Indeed, there are at most $1/\varepsilon$ prime factors of $Z$
above $M^\varepsilon$, counted with multiplicity. Multiply the
others successively, starting a new product whenever the next
factor would make the product exceed $M^\varepsilon$.
Any two successive groups together exceed $M^\varepsilon$.
Pairing the groups gives at most $2/\varepsilon+2$ of them.
Since $\tau(ab)\le\tau(a)\tau(b)$, taking a product with the largest
divisor count, or 1 if there is none, proves \eqref{eq:small_divisors}.

Suppose $b(K_0)\le K_0/100$. For $2\le Y\le M^\varepsilon$ put
$t=\lceil2\log_2(2Y)\rceil<K_0/10$. Of the disjoint intervals of
$t$ positions starting at $0,t,2t,\ldots$ below $K_0$, some
interval has at most $t/8$ fixed positions. Otherwise more than
$(K_0-t)/8$ would be fixed. Multiplication by a power of 2 permutes
the reduced fractions of each odd denominator. Their spacing for
denominators in $[Y,2Y)$ is at least $(2Y)^{-2}$. By
Lemma~\ref{lem:grid},
\begin{equation}\label{eq:divisor_fourier}
 \frac1Y\sum_{\substack{Y\le d<2Y\\d\ {\rm odd}}}
 \sum_{\substack{a\bmod d\\(a,d)=1}}P(a/d)
 \ll Y^{-1}2^{t/8+t/200}\ll Y^{-1/2}.
\end{equation}

Since $Z$ is odd, only odd divisors occur in \eqref{eq:small_divisors}.
Expand $\1_{l\mid Z}=l^{-1}\sum_{a\bmod l}\e(aZ/l)$ and reduce the
fractions. For a given reduced fraction of denominator $d$ the
coefficient is at most
\[
 \sum_{v\le M^\varepsilon/d}\frac{\tau(dv)^{D_A}}{dv}
 \le\frac{\tau(d)^{D_A}}d\sum_{v\le M^\varepsilon}
                    \frac{\tau(v)^{D_A}}v
 \ll_A \frac{\tau(d)^{D_A}}d K^{2^{D_A}}.
\]
To see the last inequality, let $\tau_j$ count ordered
factorizations into $j$ positive integers. Then
$\tau^{D}\le\tau_{2^D}$ for integers $D\ge0$. This follows by
induction on prime powers, since $\tau_{2j}=\tau_j*\tau_j$ and
$\sum_{a+b=e}(a+1)^D(b+1)^D\ge(e+1)^{D+1}$.
The harmonic sum for $\tau_j$ is at most $(1+\log M)^j$.

This bounds the term $d=1$ by $O_A(K^{2^{D_A}})$. For $d>1$ use
$\tau(d)^{D_A}\ll_A d^{1/4}$ and \eqref{eq:divisor_fourier},
and sum $Y^{-1/4}$ over powers of 2. Finally the part with
$b(K_0)>K_0/100$ is $O(M^{-c_0+o(1)})$ by \eqref{eq:many}
and $\tau(Z)^A=M^{o(1)}$. This proves \eqref{eq:divisor_moments}.
In particular, for any event $\mathcal E$, Cauchy's inequality
followed by H\"older's inequality gives
\begin{equation}\label{eq:discard_event}
 \E\left[\1_{\mathcal E}\prod_{i=1}^3\tau(X_i)\right]
 \le\Prob(\mathcal E)^{1/2}\prod_{i=1}^3(\E\tau(X_i)^6)^{1/6}
 \ll K^{C_6/2}\Prob(\mathcal E)^{1/2}.
\end{equation}

\section{Two character sums}\label{sec:char}

Let $\mu$ and $\varphi$ be the M\"obius function and Euler's
function, respectively. For a primitive character $\chi$ of
conductor $q\le Q$, put
\[
 c_r(n)=\sum_{\substack{a\bmod r\\(a,r)=1}}\e(an/r),\qquad
 F_{\chi,Q}(n)=\frac{q\overline{\chi(n)}}{\varphi(q)}
 \sum_{\substack{r\le Q\\(r,q)=1}}\frac{\mu(r)}{\varphi(r)}c_r(n).
\]
Write $\Lambda_Q=F_{1,Q}$ for the character of conductor 1.
With $\mathfrak t(\chi)=\sum_{a\bmod q}\chi(a)\e(a/q)$, we have
\begin{equation}\label{eq:gauss}
 F_{\chi,Q}(n)=\overline{\mathfrak t(\chi)}
 \sum_{\substack{r\le Q\\(r,q)=1}}
 \frac{\mu(r)\overline{\chi(r)}}{\varphi(qr)}
 \sum_{\substack{b\bmod qr\\(b,r)=1}}\chi(b)\e(bn/(qr)).
\end{equation}
In fact, writing $b=ra+qc$ with $a\bmod q$, $c\bmod r$,
we see that the inner sum equals
$\chi(r)\overline{\chi(n)}\mathfrak t(\chi)c_r(n)$.
Now use $|\mathfrak t(\chi)|^2=q$.

For the conditional average in Section~\ref{sec:prime_estimate}
we shall use the following two estimates. They follow from the
same count of pairs of fractions. We adapt the argument of
Leng and Sawhney \cite[Lemmas 6.7, 6.8 and Appendix A]{ls}.

\begin{lemma}\label{lem:pair}
Suppose \eqref{eq:conditioning_failure} holds. Let $\chi_1,\chi_2$
be primitive characters of conductors $q_1,q_2\le Q$, respectively,
and put $R=[q_1,q_2]$. If $(T,R)\le R^{1/20}$, then
\begin{equation}\label{eq:pair_bound}
 \left|\E_{\cB} F_{\chi_1,Q}(X_1)F_{\chi_2,Q}(X_2)\right|
 \ll_D K^{O_D(1)} R^{-1/20}.
\end{equation}
Moreover, for every fixed $B_0>0$,
\begin{equation}\label{eq:off_diagonal}
 \sum_{\substack{r,s\le Q\\r,s\ {\rm odd}}}
 \frac{|\mu(r)\mu(s)|}{\varphi(r)\varphi(s)}
 \sum_{\substack{a\bmod r,\,b\bmod s\\(a,r)=(b,s)=1\\
                         a/r-b/s\notin\Z}}
 P(a/r-b/s)\ll_{B_0,D}K^{-B_0}.
\end{equation}
\end{lemma}

\begin{proof}
Put $U=(q_1,q_2)$. In the two sums in \eqref{eq:gauss} let $r_i$
be squarefree with $(r_i,q_i)=1$ and let $b_i$ denote the corresponding
numerator. Replace both $b_i$ by $b_i+tq_i r_i/U$ and average over
$t\bmod U$. This permutes the allowed residues since $r_i\mid
q_i r_i/U$. The extra exponential factor is $\e(tT/U)$.
As $X_2=T-X_1$, the absolute value of the resulting average for
each pair of numerators, apart from the coefficients, is
\[
 P\left(\frac{b_1}{q_1r_1}-\frac{b_2}{q_2r_2}\right)\mathcal W,
 \quad
 \mathcal W=\left|\frac1U\sum_{t\bmod U}
 \e(tT/U)\prod_{i=1}^2\chi_i(b_i+tq_i r_i/U)\right|.
\]

We first prove that, with $\omega(R)$ denoting the number of
distinct prime factors of $R$,
\begin{equation}\label{eq:local}
 \frac{U}{\sqrt{q_1q_2}}\,\mathcal W
 \le 3^{\omega(R)}R^{-1/8}(T,R)^{1/2}.
\end{equation}
For $p^a\parallel R$ put $b=v_p(U)$ and $\nu=v_p(T)$.
The factor of $U/\sqrt{q_1q_2}$ at $p$ is $p^{-(a-b)/2}$.
For $b<3a/4$ this is at most $p^{-a/8}$ and the character average
has modulus at most 1.

Let $b\ge3a/4$ and interchange the two characters at $p$ if necessary
so that $a_1=v_p(q_1)=a$, $a_2=v_p(q_2)=b$.
By the Chinese remainder theorem we may write
$t=\sum_{p^b\parallel U,\,b>0}(U/p^b)z_p\bmod U$, with the $z_p$
independent modulo $p^b$. Modulo $p^{a_i}$ the shift of $b_i$ is
$p^{a_i-b}(q_i/p^{a_i})r_i z_p$. Since $(q_i/p^{a_i})r_i$ is a unit
at $p$, the factor of $\mathcal W$ at $p$ is the modulus of
\begin{equation}\label{eq:paverage}
 \frac1{p^b}\sum_{z\bmod p^b}
 \psi_1(c_1+p^{a-b}z)\psi_2(c_2+z)\e(Tz/p^b)
\end{equation}
for some $c_1,c_2$. Here $\psi_i$ is primitive modulo $p^{a_i}$,
since otherwise the conductor of $\chi_i$ could be reduced.
For $\nu\ge a$ the trivial bound suffices.

\smallskip
\noindent\textit{Case 1. $a=b=1$ and $p\nmid T$.}
If $c_1=c_2$, a Gauss sum gives a bound $p^{-1/2}$ for
\eqref{eq:paverage}, or $p^{-1}$ if the product character is
principal. Otherwise put $f(z)=\psi_1(c_1+z)\psi_2(c_2+z)$.
Squaring the modulus in \eqref{eq:paverage} and putting $h$ equal
to the difference of the two variables gives at most
\[
 \frac1p\sum_{h\bmod p}
 \left|\frac1p\sum_{z\bmod p}f(z+h)\overline{f(z)}\right|.
\]
For $h\ne0,\pm(c_1-c_2)$ the four linear factors have distinct
roots. Writing the two nonprincipal characters as powers of a
generator, the exponents at the four roots are nonzero modulo
$p-1$. Thus the polynomial is not a $(p-1)$st power. The Weil
bound \cite[Theorem 11.23]{ik} gives $3/\sqrt p$ for the inner
absolute value. The exceptional $h$ contribute at most $3/p$.
Taking square roots gives a bound $3p^{-1/4}$, as desired.

\smallskip
\noindent\textit{Case 2. $a\ge2$ and $\nu<a$.}
Let $j=\lfloor b/2\rfloor$. Then $j\ge a/4$ since $b\ge3a/4$
(the cases $a=2,3$ follow directly). Put $U_1=c_1+p^{a-b}z$
and $U_2=c_2+z$. We need only consider $p\nmid U_1U_2$.
Since $2j\le a_i$, multiplication of $1+p^{a_i-j}y$ modulo
$p^{a_i}$ corresponds to addition of $y$ modulo $p^j$. Hence
\[
 \psi_i(1+p^{a_i-j}y)=\e(\xi_i y/p^j)
\]
for some integer $\xi_i$. Replace $z$ by $z+p^{b-j}y$ in
\eqref{eq:paverage} and average over $y\bmod p^j$. The extra factor is
$\e((T+\xi_1/U_1+\xi_2/U_2)y/p^j)$, with inverses taken modulo $p^j$.
By orthogonality the contribution is zero unless
\[
 f(z):=TU_1U_2+\xi_1U_2+\xi_2U_1\equiv0\pmod{p^j}.
\]
The leading coefficient of this quadratic has valuation $h=a-b+\nu$.
If $h<j$, put $l=\lceil(j-h)/2\rceil$. Its roots modulo $p^j$
lie in at most two classes modulo $p^l$. Indeed, given three roots
$z_1,z_2,z_3$ in distinct classes, Lagrange interpolation gives
\[
 Tp^{a-b}=\sum_{i=1}^3
 \frac{f(z_i)}{\prod_{s\ne i}(z_i-z_s)}.
\]
Every denominator has valuation at most $2l-2<j-h$, so every term
on the right has valuation greater than $h$, a contradiction.
Thus the proportion of admissible $z$ is at most $2p^{-l}$.
For $h\ge j$ use the bound 1. Including the factor $p^{-(a-b)/2}$
we obtain in either case at most
\[
 2p^{-(a-b)/2-\max(0,j-h)/2}
 \le 2p^{-j/2+\nu/2}\le 2p^{-a/8+\nu/2}.
\]
Multiplying the bounds at all primes proves \eqref{eq:local}.

It remains to count the pairs giving the same frequency. Write
$r_i=e_i f_i$, where all prime factors of $e_i$ divide $R$ and
$(f_i,R)=1$. Set $s=[f_1,f_2]$. Since $r_i$ is squarefree and
$(r_i,q_i)=1$, the primes of $e_i$ already occur in the other
conductor. Hence
\[
 [q_1r_1,q_2r_2]=Rs,\qquad
 (q_1r_1,q_2r_2)=Ue_1e_2(f_1,f_2).
\]
On all pairs of residues the map
$(b_1,b_2)\mapsto b_1/(q_1r_1)-b_2/(q_2r_2)\pmod1$
has image of order $Rs$, by B\'ezout's identity. Its kernel has
order $(q_1r_1,q_2r_2)$. This bounds the number of allowed pairs
giving each $h/(Rs)$. Let $\mathcal W_*$ be the maximum of
$\mathcal W$ over these pairs. By \eqref{eq:gauss} and
$n/\varphi(n)\ll\log(2n)$ the sum of the absolute coefficients
after the shift is at most
\[
 \frac{\sqrt{q_1q_2}\,Ue_1e_2(f_1,f_2)}{\varphi(q_1r_1)\varphi(q_2r_2)}
 \mathcal W_*
 \ll \frac{K^2}{s}\frac{U}{\sqrt{q_1q_2}}\mathcal W_* .
\]
There are at most $4^{\omega(R)}$ choices of $e_1,e_2$ and
$3^{\omega(s)}$ choices of $f_1,f_2$. Upon reduction the denominator
has the form $dn$ with $d\mid R$, $n\mid s$ and $(n,R)=1$.
For each $s$ a given reduced fraction occurs only once among the
$h/(Rs)$ modulo one. Since
\[
 \sum_{\substack{s\le Q^2\\n\mid s}}\frac{3^{\omega(s)}}s
 \le\frac{3^{\omega(n)}}n\sum_{v\le Q^2}\frac{\tau_3(v)}v
 \ll K^3\frac{3^{\omega(n)}}n,
\]
it follows from \eqref{eq:local} that the total weight of each
reduced fraction of denominator $dn$ is
\begin{equation}\label{eq:weight}
 \ll K^5\,12^{\omega(R)}R^{-1/8}(T,R)^{1/2}
                   \frac{3^{\omega(n)}}n .
\end{equation}

Since $a^{\omega(v)}=v^{o(1)}$ for fixed $a>1$, we have
$3^{\omega(n)}/n\ll Y^{-1/2}$ for $Y\le n<2Y$, $Y=1,2,4,\ldots$. Multiplying \eqref{eq:weight} by
$P$ at each fraction and using \eqref{eq:sieve} with $R,2Y$,
we obtain, when $(T,R)\le R^{1/20}$, a total of at most
\[
 K^{O_D(1)} R^{-1/8+1/40+1/25+o(1)}
       \sum_{Y=1,2,4,\ldots}Y^{-1/2+1/25}.
\]
This proves \eqref{eq:pair_bound}, since $-1/8+1/40+1/25<-1/20$.

For \eqref{eq:off_diagonal} take $q_1=q_2=1$ in the same count.
There is no shift, and \eqref{eq:weight} bounds the sum of the
absolute coefficients by $O(K^5 3^{\omega(n)}/n)$.
Here $n>1$ is odd. The part with $Y\ge K^{D_0}$ is $\ll_D K^{O_D(1)-23D_0/50}$, which suffices for large
$D_0$ in terms of $D,B_0$. For $Y<K^{D_0}$ there are
$O(K^{2D_0})$ fractions. Apply \eqref{eq:smallfreq} with
$D_0+1$ in place of $B_0$. This proves \eqref{eq:off_diagonal}.
\end{proof}

\section{Proof of Lemma~\ref{lem:prime_count}}\label{sec:average}

\subsection{Approximation of the prime weights}
We use the notation of Section~\ref{sec:char}. Let $\Lambda'(n)$
be $\log n$ for primes $n$ and 0 otherwise. With $Q=M^{1/9}$ let $\Xi$ consist of the zeros $\rho$
of primitive Dirichlet $L$-functions of conductor at most $Q$
satisfying $\Re\rho\ge8/9$, $|\Im\rho|\le Q$. Each zero is counted
with its multiplicity for each corresponding character $\chi_\rho$.
Put
\[
 \Lambda^\#(n)=\Lambda_Q(n)-\sum_{\rho\in\Xi}
                      n^{\rho-1}F_{\chi_\rho,Q}(n).
\]
By Green \cite[Definitions 4.1--4.4 and Propositions 4.6, 5.1]{green},
taking $\sigma_0=1/9$ and using \eqref{eq:gauss}, we have
\begin{align}
 \sup_{\xi\in\mathbb R}
 \left|\sum_{n\le M}(\Lambda'(n)-\Lambda^\#(n))\e(n\xi)\right|
 &\le M^{1+o(1)}Q^{-1/6}=M^{53/54+o(1)},\label{eq:green_estimates}\\
 \#\{\rho\in\Xi:1-\Re\rho\le u\}
 &\ll Q^{8u}\qquad(0\le u\le1/9).\label{eq:zero_count}
\end{align}
We use the numbering in the arXiv versions of \cite{green} and
\cite{ls}. By \cite[Lemma 4.6]{ls},
$|F_{\chi,Q}(n)|\ll K^3\tau(n)$ for $M^{0.98}\le n\le M$.

Write $u_\rho=1-\Re\rho$ and $w_\rho=M^{-0.98u_\rho}$.
For any $u_0\ge0$, split $u_\rho\ge u_0$ into intervals
$[u_0+j/\log M,u_0+(j+1)/\log M)$, $j\ge0$. By \eqref{eq:zero_count},
\begin{equation}\label{eq:zeroweights}
 \sum_{\substack{\rho\in\Xi\\u_\rho\ge u_0}}w_\rho
 \ll\sum_{j\ge0}\exp\left(-\left(0.98-\frac89\right)
                                (u_0\log M+j)\right)
 \ll M^{-u_0/12}.
\end{equation}
In particular, taking $u_0=0$ and using $|n^{\rho-1}|\le w_\rho$,
we obtain
\begin{equation}\label{eq:model_bounds}
 |\Lambda^\#(n)|+|\Lambda_Q(n)|\ll K^3\tau(n)
 \qquad(M^{0.98}\le n\le M).
\end{equation}

We claim that
\begin{equation}\label{eq:replace_lambda}
 \E\prod_{i=1}^3\Lambda'(X_i)
 =\E\prod_{i=1}^3\Lambda^\#(X_i)
       +O\left(\frac{M^{53/54+o(1)}}{HW}\right).
\end{equation}
For fixed carries consider the sets $\cA_i$ in Lemma~\ref{lem:templates}
as subsets of $\Z/M\Z$. For a function on this group write
\[
 \widehat f(a)=\frac1M\sum_{n\bmod M}f(n)\e(-an/M),\qquad
 \|\widehat f\|_1=\sum_{a\bmod M}|\widehat f(a)|.
\]
An interval modulo $l\mid M$ has Fourier norm $O(\log(2l))$.
Indeed, only multiples of $M/l$ occur, and the coefficient at
$aM/l$, $1\le a<l$, is bounded by $1/(2\min(a,l-a))$ by the
geometric sum formula. The constant coefficient is at most 1.

In $x_i$ each digit ranges over an interval, possibly a singleton.
For a digit of base $R$ at place $P$ this restricts $x_i$ to an
interval modulo $PR$. On odd integers $X_i=2x_i+1$ it is an
interval condition modulo $2PR$, which divides $M$ since
$PR\mid B$ and $2B<M$. Oddness itself is a condition modulo 2.
The leading digit and the bounds $y/10<X_i\le N$ give ordinary
intervals. There are $O(k+\log L)$ conditions by \eqref{eq:cost}.
As multiplication corresponds to convolution, we get
\[
 \|\widehat{\1_{\cA_i}}\|_1\le (C\log M)^{O(k+\log L)}=M^{o(1)}.
\]

For $f=\Lambda'$ or $\Lambda^\#$ let
$S_i(f,\xi)=\sum_{n\in\cA_i} f(n)\e(n\xi)$.
Expanding $\1_{\cA_i}$ by Fourier inversion in \eqref{eq:green_estimates}
gives $\|S_i(\Lambda',\cdot)-S_i(\Lambda^\#,\cdot)\|_\infty
\le M^{53/54+o(1)}$. By Parseval's identity and \eqref{eq:model_bounds},
\[
 \int_0^1|S_i(f,\xi)|^2\,d\xi
 =\sum_{n\in\cA_i}|f(n)|^2\le HW M^{o(1)},
\]
since $|\cA_i|\le H|I_i|\ll HW$ and $\tau(n)=M^{o(1)}$.
The sum with weight $\prod_i f(X_i)$ for these carries is
$\int_0^1\e(-N\xi)\prod_i S_i(f,\xi)\,d\xi$.
Replace one factor at a time and apply Cauchy's inequality to
the other two. The error for each replacement is
$O(M^{53/54+o(1)}HW)$. Summing over at most $3^k=M^{o(1)}$
choices of carries and dividing by $|\Omega|\asymp(HW)^2$ gives
\eqref{eq:replace_lambda}. By \eqref{eq:analytic_size} the error
is $O(M^{53/54-\theta+o(1)})$. It is here that we need
$\theta>53/54$ and that we use all the leading digits in $I_i$.

\subsection{The contribution of the zeros}
We prove that for every fixed $F>0$,
\begin{equation}\label{eq:remove_corrections}
 \E\prod_{i=1}^3\Lambda^\#(X_i)
 =\E\prod_{i=1}^3\Lambda_Q(X_i)+O_F(K^{-F}).
\end{equation}
In expanding the left side let $\rho=1$ correspond to $\Lambda_Q$,
with $\chi_1$ the character of conductor 1 and $w_1=1$.
Put $\eta=(\log\log M)^2/\log M$. By \eqref{eq:zeroweights},
the sum of the weights with $u_\rho>\eta$ is smaller than any
negative power of $K$. Since the sum of all weights is bounded,
the total contribution of terms containing such a zero is
\[
 \ll K^9\,\E\left[\prod_i\tau(X_i)\right]M^{-\eta/12}
 \ll_F K^{-F}
\]
by \eqref{eq:discard_event}. For every remaining zero, the conductor
$q$ of its character satisfies
\begin{equation}\label{eq:large_conductor}
 q\gg_E K^E\qquad\text{for every fixed }E>0
\end{equation}
by Leng and Sawhney \cite[Lemma 4.7]{ls}. Owing to Siegel's theorem,
the thresholds in Theorems~\ref{thm:main} and~\ref{th:onset} are
ineffective.

Consider a term with at least one remaining zero. Renumber the
variables so that $\rho_2$ is a zero. Write $q_i$ for the conductor
of $\chi_{\rho_i}$ and $R=[q_1,q_2]\le Q^2$. We first show that
\begin{equation}\label{eq:gcd}
 \Prob((N-X_3,R)>R^{1/20})\ll_D K^{-D}
\end{equation}
for any fixed $D>0$. Use the conditioning $\cB$ of
Section~\ref{sec:prime_estimate} for the ordered pair $(X_3,X_1)$,
so that $X_3$ has free binary digits. Under \eqref{eq:conditioning_failure},
for $d\mid R$ orthogonality and \eqref{eq:sieve} with parameters
$d,1$ give
\[
 \Prob(X_3\equiv N\pmod d\mid\cB)
 \le\frac1d\sum_{a\bmod d}P(a/d)
 \ll_D K^{O_D(1)}d^{-24/25}.
\]
Indeed, the reduced denominators in this sum run over the divisors
of $d$. Sum over $d\mid R$ with $d>R^{1/20}$. The result is
$\ll_D K^{O_D(1)}\tau(R)R^{-24/500}\ll_D K^{-D}$ by
\eqref{eq:large_conductor}, since $R\ge q_2$ and $\tau(R)=R^{o(1)}$.
The exceptional probability in \eqref{eq:conditioning_failure}
is $O_D(K^{-D})$, which proves \eqref{eq:gcd}.

Now use $\cB$ for $(X_1,X_2)$. Apart from a set of probability
$O_D(K^{-D})$, both \eqref{eq:conditioning_failure} and
$(T,R)\le R^{1/20}$ hold. By \eqref{eq:discard_event} the
contribution of this exceptional set is
\[
 O_D\left(w_{\rho_1}w_{\rho_2}w_{\rho_3} K^{9+C_6/2-D/2}\right).
\]
Take $D>2F+24+C_6$. On conditioning, $X_3$ is fixed, and each
of $X_1,X_2$ varies by at most $2^{K_0}\le M^{3/4}$. For $i=1,2$,
\[
 \left|\frac{d}{dx}x^{\rho_i-1}\right|
 \le(1+Q)M^{-0.98}w_{\rho_i}\qquad (x\ge M^{0.98}).
\]
Thus we may replace $X_i^{\rho_i-1}$ by its value at any one
point of the conditional set, with total error in the term
$\ll w_{\rho_1}w_{\rho_2}w_{\rho_3}M^{-1/10}$, since
$3/4+1/9-0.98<-1/10$ and the three $F_{\chi,Q}$ are $M^{o(1)}$.

By \eqref{eq:pair_bound} of Lemma~\ref{lem:pair}, the remaining
contribution after averaging over $\cB$ is
\[
 \ll_D w_{\rho_1}w_{\rho_2}w_{\rho_3}
 K^{O_D(1)}R^{-1/20}\E\tau(X_3)
 \ll_F w_{\rho_1}w_{\rho_2}w_{\rho_3}K^{-F},
\]
where we used \eqref{eq:divisor_moments} and then took $E$ large
enough in \eqref{eq:large_conductor}. The sum of the products of
the three weights is bounded by \eqref{eq:zeroweights}. This proves
\eqref{eq:remove_corrections}.

\subsection{The main term}
For odd $x$ we have $c_{2r}(x)=-c_r(x)$ for odd $r$. Pairing the
even squarefree denominators with the odd ones gives
\[
 \Lambda_Q(x)=\sum_{\substack{r\le Q\\r\ {\rm odd}}}
 \frac{\mu(r)a_Q(r)}{\varphi(r)}c_r(x),\qquad
 a_Q(r)=1+\1_{2r\le Q}.
\]
Use $\cB$ first for $(X_1,X_2)$. In the product of the two sums
the exponential factor is
\[
 \e(aX_1/r+bX_2/s)=\e(bT/s)\e((a/r-b/s)X_1).
\]
Under \eqref{eq:conditioning_failure}, the terms with
$a/r-b/s\notin\Z$ contribute $O_{B_0,D}(K^{-B_0})$ by
\eqref{eq:off_diagonal}. Otherwise $r=s$ and $a=b$ as reduced
residues, including $r=s=1$. Hence
\begin{align*}
 \E_{\cB}\Lambda_Q(X_1)\Lambda_Q(X_2)
 &=A_Q(T)+O_{B_0,D}(K^{-B_0}),\\
 A_Q(T)&=\sum_{\substack{r\le Q\\r\ {\rm odd}}}
        \frac{\mu(r)^2a_Q(r)^2}{\varphi(r)^2}c_r(T).
\end{align*}
Since $|c_r(T)|\le\varphi(r)$ and
$\mu(r)^2/\varphi(r)\le\tau(r)/r$, we have $|A_Q(T)|\ll K^2$.
Multiply by $\Lambda_Q(X_3)$ and average. By
\eqref{eq:divisor_moments} and \eqref{eq:model_bounds} the error
is $\ll_{B_0,D}K^{3+C_1-B_0}$ on the indicated set.
On the exceptional set both products are bounded by
$O(K^9\prod_i\tau(X_i))$, so \eqref{eq:discard_event} applies.
Taking $D$ as before and $B_0>F+4+C_1$, we obtain
\[
 \E\prod_{i=1}^3\Lambda_Q(X_i)
 =\E[A_Q(N-X_3)\Lambda_Q(X_3)]+O_F(K^{-F}).
\]

Next use $\cB$ for $(X_3,X_1)$. Expanding the last two factors
gives
\[
 \e(a(N-X_3)/r+bX_3/s)=\e(aN/r)\e((b/s-a/r)X_3).
\]
The absolute coefficient is at most
$8|\mu(r)\mu(s)|/(\varphi(r)^2\varphi(s))$, so
\eqref{eq:off_diagonal} again applies. The exceptional set is
handled as above, since $|A_Q(N-X_3)\Lambda_Q(X_3)|\ll K^5\tau(X_3)$.
Summing the equal frequencies gives
\[
 \E\prod_{i=1}^3\Lambda_Q(X_i)
 =\sum_{\substack{r\le Q\\r\ {\rm odd}}}
 \frac{\mu(r)^3a_Q(r)^3}{\varphi(r)^3}c_r(N)+O_F(K^{-F}).
\]
For $r\le Q/2$ we have $a_Q(r)=2$, and the tail is
$\ll\sum_{r>Q/2}\varphi(r)^{-2}\ll Q^{-1/2}$.
By multiplicativity and $c_p(N)=p\1_{p\mid N}-1$, the main term is
\[
 8\prod_{p>2}\left(1-\frac{p\1_{p\mid N}-1}{(p-1)^3}\right)
 \ge8\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)>0.
\]
By \eqref{eq:replace_lambda} and \eqref{eq:remove_corrections}
the same formula holds for the prime weights. If two coordinates
are equal, the remaining one is determined by their common value.
These triples contribute $O(MK^3/|\Omega|)$ to the average, which
saves a power of $M$ by \eqref{eq:analytic_family} and
\eqref{eq:analytic_size}. Finally $\log p_i\le\log N\ll L$.
This completes the proof of Lemma~\ref{lem:prime_count}.

\section{Proofs of Theorems~\ref{thm:main} and~\ref{th:onset}}
\label{sec:main_proof}

Retain the polynomials left by Proposition~\ref{prop:pairs}.
Choose the shifts $\tau_i(c)$
independently and uniformly modulo $b_i$. For each $P\in\cP_k$
choose one of the $D_k$ possibilities in \eqref{eq:cost} uniformly,
and choose $s(P)$ with probability
\begin{equation}\label{eq:law}
 \nu_k(s)=\frac{s^{\alpha-1}}{\sum_{t=1}^{S_k}t^{\alpha-1}}
 \asymp \frac{s^{\alpha-1}}{S_k^\alpha}\qquad(1\le s\le S_k).
\end{equation}
All these choices are independent. Let $U$ consist of the primes
among the integers $q(P)$ so obtained. The law \eqref{eq:law}
will also give the required upper bound for $U(x)$.

Fix the data in \eqref{eq:range} and retain the notation of
Section~\ref{sec:templates}. Since $s\in I_j$ implies $s<N/B$,
and $\alpha<1$, we have
\begin{equation}\label{eq:mass}
 \nu_k(s)\gg \frac{(N/B)^{\alpha-1}}{(Z_{k+1}/B)^\alpha}
             =\frac{BN^{\alpha-1}}{Z_{k+1}^\alpha}.
\end{equation}
Put $h=\max\{i:L_i\le L^{1/4}\}$.

\begin{lemma}\label{lem:prefix}
Each class in $G_h$ contains $(1+o(1))2^{d_k}/(d_kH_h)$
members of $\cP_k$, uniformly as $L\to\infty$.
\end{lemma}

\begin{proof}
Before the deletion this follows from \cite[Lemma 2.1]{polynomial}
for $h>0$, since $H_h$ is odd, $g_h$ is monic and
$(\deg g_h)^2\le L^{1/2}=o(d_k)$. For $h=0$ use the prime polynomial
theorem. At most three $\pi_i$ have degree $d_k$. By
Proposition~\ref{prop:pairs} the loss even in one class is
$O(1+L2^{d_k-\sqrt L})=o(2^{d_k}/(d_kH_h))$, as
$H_h\le2^{L^{1/4}}$.
\end{proof}

\begin{lemma}\label{lem:realise}
Let
\[
 \mathcal M=\frac{2^{3d_k-L}|\cS|}{L^6D_k^3}
             \left(\frac{BN^{\alpha-1}}{Z_{k+1}^\alpha}\right)^3.
\]
There is a constant $c>0$ such that, except with probability at
most $\exp(-cL^6)+\exp(-c\mathcal M)$, at least $c\mathcal M$
representations counted by $r_U(N,\mathbf a,y)$ are obtained
at stage $k$ with leading digits in $\cS$.
\end{lemma}

\begin{proof}
We first estimate the probability with respect to the shifts.
For every group meeting $[h,k)$,
\[
 2L_j^2\ge L_{j'}\ge L_{h+1}>L^{1/4},\qquad
 L_j^{120}>2^{-60}L^{15}>3L^{12}.
\]
In each such group take $3L^{12}$ distinct colors with first
coordinate $\min(k,j')$, three for each of $L^{12}$ trials.
In the other groups keep the colors fixed. For each trial make
the choices in Section~\ref{sec:templates}, including those at
marked blocks below $h$ if the group meets $[h,k)$.
All these choices can be made before the shifts are known.

Condition on all shifts in blocks $i<h$. For a fixed trial
write $c_{j,i}$ for the color of the $j$th summand in the group
containing $i$. The three vectors
$(\tau_i(c_{j,i}))_{h\le i<k}$ are independent and uniform in the
kernel of $G_k\to G_h$. They are also independent from trial to
trial, since the maps at different blocks are independent and
the indicated colors are all distinct within each group.

By Lemma~\ref{lem:prime_count}, in each trial there are
$\gg H^2|\cS|/L^3$ ordered triples of distinct primes.
For each such triple we seek distinct $P_1,P_2,P_3\in\cP_k$
satisfying
\begin{equation}\label{eq:labels}
 \lambda_i(P_j)=e_{j,i}-\tau_i(c_{j,i})\pmod{b_i}
 \quad(0\le i<k,\ 1\le j\le3).
\end{equation}
For each $j$ the full vector determines at most one polynomial
since $d_k<L$. Its first $h$ coordinates have already been fixed.
If the corresponding class contains $r$ polynomials, there are
$r$ successful choices among $H/H_h$ equally likely extensions.
By Lemma~\ref{lem:prefix} the probability is therefore
\[
 \frac{rH_h}H\gg\frac{2^{d_k}}{d_k H}.
\]
Given success in all three positions, the polynomials are independent
and uniform in their respective classes. The probability of a
coincidence is $O(d_kH_h2^{-d_k})=o(1)$.

Let $Z$ count the prime triples giving distinct polynomials in this
trial and put $V=2^{3d_k-L}$. For the conditional expectation we get
\begin{equation}\label{eq:mean}
 \E(Z\mid\text{shifts below }h)
 \gg\frac{H^2|\cS|}{L^3}
     \left(\frac{2^{d_k}}{d_k H}\right)^3
 \gg \frac{V|\cS|}{L^6}.
\end{equation}
On the other hand, adding \eqref{eq:labels} over $j$ gives
\[
 \lambda_i(P_1P_2P_3)=w_i-\sum_{j=1}^3\tau_i(c_{j,i})\pmod{b_i}.
\]
Thus all the products lie in one class modulo $g_k$. There are
exactly $V$ monic polynomials of degree $3d_k$ in this class,
since the quotient on division by $g_k$ is monic of degree $3d_k-L$.
Each has at most six ordered factorizations into three irreducibles.
Given the ordered polynomials and the leading digits, all entries,
carries and auxiliary digits are determined. Hence $Z\le6V|\cS|$.

By \eqref{eq:mean}, for $z_0=c_1V|\cS|/L^6$ with $c_1>0$
sufficiently small, the conditional mean is at least $2z_0$.
In this conditional probability space we have
\[
 2z_0\le\E Z\le z_0+6V|\cS|\Prob(Z\ge z_0).
\]
Thus the probability of success is at least $c_1/(6L^6)$.
By independence the probability that all trials fail is at most
$(1-c_1/(6L^6))^{L^{12}}\le\exp(-c_1L^6/6)$.
This bound is independent of the shifts below $h$.

Take the first successful trial, using only the shifts.
If two unordered triples of polynomials in this trial have a
common member, cancel it modulo $g_k$. The two remaining products
are congruent and have degree $2d_k<L$, so they coincide.
Unique factorization gives the same unordered triple
(cf.~\cite[Lemma 3.1]{polynomial}). For each unordered triple keep
an ordering giving the largest number of prime triples. At least
$z_0/6$ prime triples remain.

Now choose the digits of the polynomials. For one retained ordering
each prescribed prime triple has probability
\[
 D_k^{-3}\nu_k(s_1)\nu_k(s_2)\nu_k(s_3).
\]
Indeed, the two marked blocks of a group, when both present, use
the same color for each polynomial. For this ordering different
prime triples have different leading digits, so their events are
mutually exclusive and their probabilities add. Different unordered
triples use disjoint polynomials, so their indicators of success
are independent. By \eqref{eq:mass} the mean $\mu_0$ of their sum
satisfies
\[
 \mu_0\gg \frac{z_0}{D_k^3}
       \left(\frac{BN^{\alpha-1}}{Z_{k+1}^\alpha}\right)^3
 \gg\mathcal M.
\]
By the Chernoff inequality the probability of fewer than
$\mu_0/2$ successes is at most $\exp(-\mu_0/8)$.

Proposition~\ref{prop:pairs} ensures that different successes give
different representations. Sorting the three primes preserves the
bounds on their distances from the centers. Indeed, at least $i$
of them are at most $a_i+y$ and at least $4-i$ are at least
$a_i-y$. This proves the lemma.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:main}
and~\ref{th:onset}]
Put
\[
 V_k=\frac{2^{d_k}}{Z_{k+1}^\alpha}
     =2^{e_k+O(k+\log L)}.
\]
The equality follows from $\beta=\alpha/\theta$ and
\eqref{eq:cost}. By $|\cS|\asymp(y/B)^2$ and $B\ge2^L$,
\begin{equation}\label{eq:balance}
 \mathcal M\asymp\frac{V_k^3}{L^6D_k^3}
              \frac{B}{2^L} y^2N^{3\alpha-3}
 \gg\frac{V_k^3}{L^6D_k^3}y^2N^{3\alpha-3}.
\end{equation}
The implied constants in \eqref{eq:cost} and in
$\log_2 V_k=e_k+O(k+\log L)$ are independent of $J$. For $\alpha<\gamma$ take $J$ sufficiently large that
$V_k^3/(L^6D_k^3)\ge L^{11}$. In Theorem~\ref{thm:main},
\[
 y^2N^{3\alpha-3}=(y/N^\theta)^2\ge1.
\]
In Theorem~\ref{th:onset} take $y=N$ and $a_i=N/3$. The same
expression is $N^{3\alpha-1}$, and all three primes exceed $N/9$
by the estimate following \eqref{eq:tops}. When $\alpha=\gamma$,
\eqref{eq:steps} and \eqref{eq:balance} give
\[
 \mathcal M\gg N^{3\gamma-1}\exp(-C'\sqrt{\log N})
\]
with an absolute $C'$, since we may fix an absolute $J$ in this
case. As $3\gamma-1>0$, this exceeds $L^{10}$ for large $L$.
Thus Lemma~\ref{lem:realise} gives the required estimates, taking
$C>C'$ at the endpoint, except with probability at most
$2\exp(-cL^6)$ for each choice of $N,\mathbf a,y$.

For a fixed $N$ the intervals $I_1,I_2,I_3$ take at most $O(N^6)$
joint values, as their six integer endpoints lie in $[1,N]$.
For any one choice use the same trials, field elements and
auxiliary digits. Then $\cS$ and $\mathcal M$ are unchanged and
every successful triple works for all $\mathbf a,y$ giving these
intervals. There are $\exp(O(L))$ integers $N$ in
\eqref{eq:range}. Thus the probability of any failure at this
stage is at most $\exp(O(L)-cL^6)$.

To bound $U(x)$ for all $x$ put
\[
 \mathcal Y_k=\sum_{P\in\cP_k}(B_ks(P))^{-\alpha}.
\]
By \eqref{eq:law}, $|\cP_k|\le2^{d_k}$ and $B_kS_k\asymp Z_{k+1}$,
\[
 \E\mathcal Y_k\ll
 \frac{2^{d_k}}{(B_kS_k)^\alpha}\sum_{s\le S_k}\frac1s
 \ll LV_k.
\]
By Markov's inequality $\mathcal Y_k\le L^2\E\mathcal Y_k$
except with probability at most $L^{-2}$. Since the $L_k$ increase
strictly from $T_0$, the probability of any failure is at most
\[
 \sum_{k\ge2}\left(L_k^{-2}+\exp(O(L_k)-cL_k^6)\right)=o(1)
 \qquad(X\to\infty).
\]
Fix a choice for which all these estimates hold. If $q(P)\le x$,
then $2^{L_k}\le B_ks(P)\le x$, and so
\[
 U(x)\le x^\alpha\sum_{L_k\le\log_2 x}\mathcal Y_k
 \ll x^\alpha\sum_{L_k\le\log_2 x}L_k^3V_k.
\]
For $\alpha<\gamma$, we have $k\ll_\alpha\log L_k$ by
\eqref{eq:steps}, and hence $V_k\le L_k^{O_\alpha(1)}$.
The sum is at most a fixed power of $\log x$. For $\alpha=\gamma$,
taking $J$ large enough gives $V_k\le2^{-\sqrt{L_k}}$, so the sum
is bounded absolutely.

By Proposition~\ref{prop:pairs}, $U$ is a common tail. The intervals
in \eqref{eq:range} cover all odd $N\ge512Z_2+3$. For
Theorem~\ref{thm:main} fix one sufficiently large $X$ and apply
\eqref{eq:necessary} of Section~\ref{sec:common} with $f(x)=\log x$. For Theorem~\ref{th:onset},
$\theta=1$ and
\[
 \log_2(512Z_2+3)=T_0+O(\log T_0)
 =\frac{\log_2 X}{1-\alpha}+O_\alpha(\log\log X).
\]
This gives the required threshold and completes the proofs.
\end{proof}

\begin{remark}
We mention without proof the extension of Theorem~\ref{thm:main}
to $ap_1+bp_2+cp_3=n$, where $a,b,c$ are fixed positive integers
with $(a,b,c)=1$. Here the equation is required to be soluble in
units modulo every prime, the nonnegative centers satisfy
$aa_1+ba_2+ca_3=n$, and the distinct primes are counted in their
assigned positions.
\end{remark}

\section*{Acknowledgments}
Huixi Li was supported by the National Natural Science Foundation
of China under Grant No.~12561001. Zhixin Liu was supported by the
Independent Innovation Foundation of Tianjin University under
Grant No.~2025XJ21-0009.

\section*{AI methodology}

Generative AI was used to develop and check proofs, search the literature, verify references and
draft and revise the text.

\end{document}